\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype,indentfirst}
\usepackage{enumitem}
\usepackage{booktabs,longtable,array}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\usepackage{xcolor}
\usepackage{fancyhdr}
\hypersetup{pdftitle={MV bases and cluster pointedness},
pdfauthor={Qiyue Tang},
pdfsubject={Kamnitzer Conjecture 6.6},
pdfkeywords={MV basis, cluster algebra, pointedness, Satake, KLR, DT twist}}
\setlist{nosep,leftmargin=1.6em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\NN}{\mathbb N}
\newcommand{\B}{\mathcal B}
\newcommand{\MV}{\mathcal B_{\mathrm{MV}}}
\newcommand{\Pol}{\operatorname{Pol}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\htop}{\operatorname{ht}}
\newcommand{\hd}{\operatorname{hd}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Ad}{\operatorname{Ad}}
\title{The Mirkovi\'c--Vilonen basis and cluster pointedness}
\author{Qiyue Tang}
\date{}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
We prove that the Mirkovi\'c--Vilonen basis of $\C[N]$ contains every
cluster monomial and that each of its elements is $g$-pointed in every
cluster, where $N$ is a maximal unipotent subgroup of a complex semisimple
group. This resolves Conjecture 6.6 in Kamnitzer's ICM 2022 survey.
\end{abstract}

\begingroup
\color{blue}
\section*{AI use and scholarly credit}
The results were developed in an approximately 88-minute Codex session
using GPT-6-Astra at high reasoning effort, followed by approximately
three hours of research using Chat-6-Pro. Codex subsequently used its
mathematical-paper-writing skill to revise the manuscript and conduct
adversarial mathematical reviews. The manuscript passed an AI-assisted review using
Rethlas-OSV~\cite{Rethlas,RethlasOSV,OSVerify}.

By posting this manuscript on this platform, I do not seek to assert
ownership of the results or claim priority. I welcome anyone interested
in preparing a finished account or checking the arguments; the eventual
scholarly credit should go to those who undertake that work.
\par
\endgroup

\section{Introduction}

Cluster algebras were introduced by Fomin and Zelevinsky to study
canonical bases and total positivity~\cite{FZ02}. Their distinguished
generators are arranged into overlapping sets, called clusters, related
by binomial exchange relations. Products of variables from one cluster
are the cluster monomials. These provide a natural family of candidate
basis elements, but generally do not span the algebra. For the coordinate
ring of a maximal unipotent subgroup, this leads to two related problems:
to identify the cluster monomials inside representation-theoretic bases,
and to understand the Laurent expansions of the remaining basis elements.
The cluster structures on double Bruhat cells of
Berenstein--Fomin--Zelevinsky supply the reduced-word coordinates underlying
this comparison~\cite{BFZ05}.

\subsection{Theta functions and positive bases}

Fock and Goncharov proposed bases of functions on cluster varieties
parametrized by integral tropical points of the dual cluster
variety~\cite{FG06}. A seed identifies these tropical points with integer
vectors, while a change of seed acts by a piecewise-linear mutation.
Thus a basis element should carry leading-exponent data that transform
consistently between charts. This formulation ties the basis problem to
the geometry of the cluster atlas.

Theta functions arose in the mirror-symmetry construction of
Gross--Hacking--Keel for log Calabi--Yau surfaces~\cite{GHK15}.
Gross--Hacking--Keel--Kontsevich developed the cluster version using
scattering diagrams and broken lines~\cite{GHKK18}. A scattering diagram
records wall-crossing transformations between torus charts; a broken line
carries a monomial that changes at the walls it crosses. Summing its final
monomials constructs a theta function. Their theory gives a canonical
middle algebra, positive multiplication, and criteria identifying it with
the upper cluster algebra. It also treats partial compactifications
obtained by allowing frozen variables to vanish. In the unipotent setting,
the resulting theta basis contains the cluster monomials and has a unit
leading Laurent term in every seed, with the other exponents in the
exchange cone~\cite[Theorem 6.4]{Kam22}.

The quantum theory supplies a second source of positivity. Davison
proved positivity of quantum cluster coefficients for skew-symmetric
quantum cluster algebras through purity in cohomological
Donaldson--Thomas theory~\cite{Dav18}. Davison and Mandel combined that
theory with scattering diagrams to construct quantum theta bases and
prove positivity of their multiplication constants; their classical
specializations recover the GHKK theta functions~\cite{DM21}.
These results distinguish two positivity questions: positivity of Laurent
expansions in cluster variables, and positivity of multiplication in a
basis. The proof below uses the second property of the MV basis to obtain
the first once cluster-monomial membership has been established.

Qin described bases parametrized by tropical points for full-rank,
injective-reachable upper cluster algebras~\cite{QinTrop}.
His degree and codegree comparison and his theory of triangular bases and
twist automorphisms provide tools for propagating leading terms between
seeds~\cite{Qin23}. For unipotent coordinate rings, the dual canonical
basis contains the cluster monomials in symmetrizable type. The
categorical approach uses determinantial modules and their convolution
products~\cite{KKKO18,KKOP23}. These results suggest asking for the same
cluster properties of a basis constructed by geometric Satake.

\subsection{The MV basis and the cluster conjecture}

The geometric Satake correspondence realizes irreducible representations
through the affine Grassmannian of the Langlands dual group. Fundamental
classes of Mirkovi\'c--Vilonen cycles give their MV bases.
Baumann--Kamnitzer--Knutson proved that these bases fit together into a
basis of the unipotent coordinate ring and that its multiplication
constants are intersection multiplicities in a fusion family~\cite{BKK20}.
In particular, these constants are nonnegative integers. The MV,
dual canonical, and dual semicanonical bases have a common crystal
parametrization, encoded by MV polytopes, although the corresponding
functions can differ. Kamnitzer characterized MV polytopes by their
chamber data and identified their crystal structure with that of the
canonical basis~\cite{KamPoly,KamCrystal}. His ICM survey organizes these comparisons
through perfect bases, polytopes, and their associated measures~\cite{Kam22}.

The cluster-monomial question already appears in the type~$A$ work of
Anderson and Kogan: their Conjecture~5.1 predicts that every cluster
monomial is an MV polynomial with a specified determinantal
description~\cite{AK06}. Bai--Dranowski--Kamnitzer computed fusion products
through the Mirkovi\'c--Vybornov isomorphism and verified the cluster
exchange relations for the upper unitriangular group of size~$4$~\cite{BDK23}.
Baumann--Gaussent--Littelmann proved that the monomials in a reduced-word
seed belong to the MV basis when the word satisfies their geometric
condition~(A)~\cite[Proposition 7.2]{BGL24}.
Reduced-word seeds form only part of the mutation class, so a passage to
arbitrary seeds is required.

In Conjecture~6.6 of his ICM 2022 report, Kamnitzer asked whether the MV
basis contains every cluster monomial and whether each MV element is
$g$-pointed in every cluster~\cite[\S6.4]{Kam22}. Here pointedness means
that a Laurent expansion has one distinguished monomial with coefficient
one and all other exponents lie in its positive exchange cone. The same
report asks separately whether the theta basis is biperfect
(Question~6.5) and whether the MV and theta bases coincide
(Conjecture~6.9). These place the cluster properties of the MV basis in
a larger comparison of geometric and scattering constructions.

Subsequent work supplies additional comparison tools. Baumann's polite
bases are compatible with extremal coproduct decompositions; the
transition between two such bases is unitriangular with respect to
polytope containment~\cite{Baumann24}. Leroux-Lapierre relates asymptotic
characters to characteristic cycles and equivariant multiplicities in
simply-laced type, and formulates the resulting evidence for a positive
canonical-to-MV comparison~\cite{LL26}. Fei constructs crystal structures
and proves biperfectness results for generic bases of upper cluster
algebras~\cite{Fei26}. His work on universal Schubert polynomials studies
finite families in type~$A$ indexed by common geometric-basis data~\cite{FeiSch26}.
These developments concern the comparison of bases through their
representation-theoretic parameters. The present argument uses polytope
containment to control Laurent support and positive multiplication to
transport that control through mutation.

\subsection{Main result}

Let \(G\) be a complex semisimple group, \(N\) its positive maximal unipotent
subgroup, and \(A_0=\C[N]\), with its standard unipotent cluster
structure for this finite root system. Passing to the simply connected cover changes neither \(N\) nor
this coordinate ring. We keep every frozen variable. The MV basis is denoted
by \(\MV\). A cluster monomial means a monomial with nonnegative integer
exponents in the mutable and frozen variables of a single seed.

For a seed \(t\), let \(m\) be the total number of variables, \(n\) the number
of mutable variables, and \(B_t\in\Z^{m\times n}\) the full exchange matrix.
Here \(X_1,\ldots,X_m\) are the algebraically independent seed variables,
\(e_j\) is the \(j\)-th standard coordinate vector, and
\(X^a=\prod_{i=1}^m X_i^{a_i}\) for \(a\in\Z^m\).
Write \(\NN=\Z_{\ge0}\) and put \(Y_j=X^{B_te_j}\).
A Laurent polynomial \(f\) is \emph{\(g\)-pointed} at \(t\) if
\[
 f=X^gF(Y),\qquad F\in\C[Y_1,\ldots,Y_n],\qquad F(0)=1.
\]
Thus the nonleading support lies in
\(g+B_t(\NN^n\setminus\{0\})\).
We use Qin's sign for the initial exchange matrix. Full column rank makes
the \(Y\)-exponents unambiguous.

\begin{theorem}\label{thm:main}
Every cluster monomial of the ring \(\C[N]\) is an
MV basis element. Every MV basis element is pointed in every seed.
In fact, the resulting leading exponents are compatible under tropical
mutation.
\end{theorem}

The proof separates initial pointedness from its propagation. Polytope
containment controls the dominance order in a reduced-word seed. We use
Baumann's unitriangular comparison of polite bases \cite{Baumann24} and
the Laurent expansions of ordinary quiver Hecke simple modules
\cite{KKOP23} to obtain the initial pointed basis. A classical propagation
criterion then uses positive multiplication and the unipotent twist to
reach arbitrary seeds. The twist preserves the localized MV basis by
cyclic rotation of invariant Satake tensors. Interval minors provide the
finite mutation path needed to start the propagation. 

\section{Positive bases and mutation}

We first work in a frozen-localized cluster algebra \(A\) contained in its
upper cluster algebra. The coefficient field is \(\C\). A positive basis
means a \(\C\)-basis whose multiplication constants are nonnegative integers.
For a seed \(t\), its Laurent ring is
\(\C[X_1(t)^{\pm1},\ldots,X_m(t)^{\pm1}]\); the upper cluster algebra
is the intersection of these rings over all seeds in the mutation class.
A seed is \emph{adapted} if every monomial in its mutable variables, times
any frozen Laurent monomial, is a basis element.

We use \([a]_+=\max(a,0)\), applied coordinatewise to vectors.
Mutation at a mutable index \(k\) replaces \(X_k\) by
\[
 X'_k=X_k^{-1}\left(\prod_iX_i^{[b_{ik}]_+}
                  +\prod_iX_i^{[-b_{ik}]_+}\right),
\]
and leaves the other variables fixed. Its exchange matrix has entries
\[
 b'_{ij}=\begin{cases}-b_{ij}&i=k\text{ or }j=k,\\
 b_{ij}+[b_{ik}]_+[b_{kj}]_+-[-b_{ik}]_+[-b_{kj}]_+&\text{otherwise}.
 \end{cases}
\]
Rows run over all variables and columns over mutable variables.
The Laurent support \(\supp_t f\) is the set of exponents with nonzero
coefficient in the expansion of \(f\) at \(t\). The dominance relation
is \(h\preceq_t g\) if \(h-g\in B_t\NN^n\). Full column rank makes it
a partial order. A complete pointed basis has one element with each head
\(g\in\Z^m\).

The tropical mutation of a head is the piecewise-linear bijection
\[
 \phi_{t',t}(g)=J_kg+g_k[B_te_k]_+-\min(g_k,0)B_te_k,
\]
where \(J_k\) changes the sign of the \(k\)-th coordinate.
Pointed elements are \emph{compatibly pointed} along a mutation path if
their heads are related by these maps. We identify the seed Laurent rings
inside their common rational function field.

\subsection{Two elementary positivity facts}

\begin{lemma}\label{lem:Laurentpositive}
If a positive basis \(\B\) is adapted to a seed \(t\), then every
\(b\in\B\) has nonnegative integral Laurent coefficients at \(t\).
\end{lemma}
\begin{proof}
Choose a mutable monomial \(D\) large enough that \(Db\) has no negative
mutable exponents. Its individual monomials, including their frozen Laurent
factors, are distinct members of \(\B\). On the other hand \(D,b\in\B\), so
their product has a nonnegative integral \(\B\)-expansion. Uniqueness of the
basis expansion identifies these coefficients with those of the Laurent
polynomial. 
\end{proof}

\begin{lemma}\label{lem:CMpositive}
Suppose the exchange column at \(k\) is nonzero. If a positive basis is
adapted to \(t\), and the new variable \(X'_k\) is a nonnegative integral
basis combination, then it is adapted to \(t'=\mu_k t\).
\end{lemma}
\begin{proof}
Let
\[
 Z=(X'_k)^d\prod_{j\ne k}X_j^{a_j},
 \qquad d\in\NN,
\]
where \(a_j\ge0\) for mutable \(j\ne k\) and \(a_j\in\Z\) for frozen \(j\).
Positivity of multiplication and the assumed positive expansion of \(X'_k\)
give a finite expansion \(Z=\sum_b n_b b\), with \(n_b\in\NN\).
Write \(M_\pm=\prod_jX_j^{[\pm b_{jk}]_+}\), so that
\(X_kX'_k=M_++M_-\), and put
\[
 R=\C[X_j^{\pm1}:j\ne k],\qquad y=M_+/M_-,
 \qquad U=M_-^d\prod_{j\ne k}X_j^{a_j}\in R^\times .
\]
The nonzero exchange column makes \(y\) a nonconstant Laurent monomial.
By Lemma~\ref{lem:Laurentpositive}, every \(b\) with \(n_b>0\) has
nonnegative integral Laurent coefficients. Since
\(Z=X_k^{-d}U(1+y)^d\), its support contains the support of each such \(b\).
Thus
\[
 b=X_k^{-d}U P_b(y),\qquad
 0\ne P_b\in\NN[y],\qquad \deg P_b\le d.
\]
Substitution of \(X_k=M_-(1+y)/X'_k\) gives
\[
 b=(X'_k)^d\,U M_-^{-d}\frac{P_b(y)}{(1+y)^d}.
\]
Laurentness in the new seed implies \(P_b(y)\in(1+y)^dR\).

The group algebra \(R\) is a free module over \(\C[y^{\pm1}]\):
choose representatives of the cosets of the rank-one lattice generated
by the exponent of \(y\) in \(\Z^{m-1}\). The identity coset is a direct
summand, so
\[
 (1+y)^dR\cap\C[y^{\pm1}]=(1+y)^d\C[y^{\pm1}].
\]
Consequently \(P_b(y)=(1+y)^dQ_b(y)\) for a Laurent polynomial \(Q_b\).
The least exponent in \(Q_b\) is nonnegative, since the constant term of
\((1+y)^d\) is one and \(P_b\) is a polynomial. The degree bound then
forces \(Q_b=c_b\) to be a positive integer.
Comparing constant terms in
\((1+y)^d=\sum_b n_bP_b(y)\) yields \(\sum_b n_bc_b=1\).
There is exactly one summand, with \(n_b=c_b=1\), and \(Z=b\).
\end{proof}

\subsection{The two-cone lemma}

\begin{lemma}\label{lem:twocone}
Let \(t'=\mu_k t\), and let \(g'=\phi_{t',t}(g)\) be the tropical mutation
of \(g\). Suppose \(f\) is \(g\)-pointed at \(t\), and
\[
 \supp_{t'}f\subseteq g'+B_{t'}\NN^n.
\]
Then \(f\) is \(g'\)-pointed at \(t'\).
\end{lemma}
\begin{proof}
Write \(f=X^gF(Y)=X'^{g'}F'(Y')\), where the support assumption says that
\(F'\) is a polynomial. Set \(z=Y'_k\). The exchange relation and matrix mutation give
\[
 Y_k=z^{-1},\qquad
 Y_j=Y'_j z^{[-b_{kj}]_+}(1+z)^{b_{kj}}\quad(j\ne k),
 \qquad
 X^g=X'^{g'}z^{[-g_k]_+}(1+z)^{g_k}.
\] Full rank embeds the rational
function field of the \(Y\)'s into that of the \(X\)'s, so these are identities
in independent variables. Set the other \(Y'_j\)'s to zero in the localized
ring where \(z\) and \(1+z\) are invertible. If
\(P(y)=F(0,\ldots,y,\ldots,0)\), then \(P(0)=1\), and
\[
 P'(z):=F'(0,\ldots,z,\ldots,0)
 =z^{[-g_k]_+}(1+z)^{g_k}P(z^{-1}).                 \tag{2.1}
\]
This is a polynomial.

If \(g_k\ge0\), a positive degree \(d=\deg P\) would give a nonzero
coefficient at \(z^{-d}\), impossible. Thus \(P=1\) and \(P'(0)=1\).
If \(g_k=-r<0\), put
\(d=\deg P\). Regularity at zero gives \(d\le r\), and regularity
at \(-1\) gives \((1+z)^r\mid z^dP(z^{-1})\).
The polynomial on the right is monic of degree \(d\), since \(P(0)=1\).
Therefore \(d=r\) and \(z^dP(z^{-1})=(1+z)^r\), so \(P'(0)=1\).
This is the desired constant term of \(F'\).
\end{proof}

\subsection{Adjacent compatibility}

A seed \(s\) is \emph{injective-reachable} if there is a seed \(s[1]\)
and a permutation \(\sigma\) of the mutable indices for which
\(I_j(s):=X_{\sigma(j)}(s[1])\) has mutable head \(-e_j\) at \(s\).
The full heads may have frozen coordinates. We fix these shifts as in
\cite[Definition 2.5.1, equation (2.6), and \S6.5]{Qin23}, and write \(s[r]\), \(r\in\Z\), for their iterates;
mutation of \(s\) in direction \(k\) corresponds to mutation of \(s[r]\)
in direction \(\sigma^r(k)\). Write \(g_{\rm uf}\) for the mutable
coordinates of \(g\). Qin's distinguished functions are
\[
 I^s_g=p_g X(s)^{[g_{\rm uf}]_+}I(s)^{[-g_{\rm uf}]_+},
                                                        \tag{2.2}
\]
with the frozen factor \(p_g\) chosen so that the leading exponent at \(s\)
is \(g\). They are compatibly pointed at \(s\) and each adjacent seed
\cite[Lemma 6.2.7]{Qin23}. 

\begin{proposition}[Classical adjacent propagation]\label{prop:adjacent}
Suppose \(\B=\{b_g:g\in\Z^m\}\) is a complete pointed basis at \(t\),
with distinct heads, and positive multiplication. Assume it is adapted
to \(t'=\mu_k t\), and every \(I_j(t')\) belongs to \(\B\), up to frozen
Laurent factors which permute the basis. Then \(\B\) is compatibly pointed
at \(t,t'\), with complete distinct labels at \(t'\).
\end{proposition}
\begin{proof}
Expand \(I^{t'}_{\phi(g)}\) in \(\B\). It is a finite nonnegative integral
combination by (2.2). At \(t\) its head is \(g\).
The elementary finite dominance-triangular argument for pointed families
with distinct heads gives coefficient \(1\) on \(b_g\), and puts all other
heads strictly in \(g+B_t\NN^n\). Indeed, a maximal head of a finite
combination cannot be cancelled by any other incomparable or smaller
head; removing maximal heads proves this assertion successively.
This is also \cite[Lemma 3.3.2]{Qin23}.

Lemma~\ref{lem:Laurentpositive} applies at \(t'\), so no Laurent
cancellation is possible in this positive basis expansion. Consequently
\[
 \supp_{t'}b_g\subseteq
 \supp_{t'} I^{t'}_{\phi(g)}
 \subseteq \phi(g)+B_{t'}\NN^n .
\]
Lemma~\ref{lem:twocone} gives a unit head at \(\phi(g)\).
Tropical mutation is a bijection of \(\Z^m\).
\end{proof}

\subsection{Propagation by the DT twist}

A monomial variation is a Laurent-ring isomorphism sending mutable
variables to the corresponding mutable variables times frozen Laurent
monomials, and inducing an invertible integer map on the frozen exponent
lattice. It identifies the exchange monomials \(Y_j\).
A Donaldson--Thomas (DT) type twist \(\eta\) is an automorphism of the
common rational function field which has, for every seed \(s\), a monomial variation
from \(s\) to its injective shift \(s[1]\), and satisfies
\[
 \eta(X_j(s))=p_j I_j(s),\qquad p_j\text{ a frozen Laurent monomial}.
 \quad(j\text{ mutable})
                                                        \tag{2.3}
\]
Variation maps preserve the \(Y\)-variables and the dominance cone, and
commute with mutation with the standard permutation of mutable indices
\cite[\S\S5.1--5.2]{Qin23}.

We record the classical calculation behind this use of variation.
After relabeling mutable indices, let two exchange matrices be \(E,F\)
and let the exponent map be
\[
 M=\begin{pmatrix}1&0\\C&A\end{pmatrix}\in\operatorname{GL}_m(\Z),
 \qquad ME=F,
\]
where the first block is the mutable identity and \(A\) acts on the
frozen lattice. For \(v=Ee_k\), \(w=Fe_k=Mv\), put
\[
 d=M(-e_k+[v]_+)-(-e_k+[w]_+).
\]
Its mutable part is zero. The exchanged binomials show that the map
after mutation is \(M'\), obtained by replacing the \(k\)-th column
of \(M\) by \(e_k+d\). The other columns and the frozen block are
unchanged. Direct matrix mutation gives
\(M'\mu_k(E)=\mu_k(F)\); equivalently, both monomial maps identify the
corresponding \(Y\)-variables and their mutation formulas.
For the extended tropical formula
\[
 \phi_E(g)=J_kg+g_k[v]_+-\min(g_k,0)v,
\]
where \(J_k\) negates the \(k\)-th coordinate, substitution gives
\(M'\phi_E(g)=\phi_F(Mg)\).
Indeed \((Mg)_k=g_k\), \(M'v=w\), and, writing
\(c=Me_k-e_k\), the remaining terms cancel by
\(c+d=M[v]_+-[w]_+\). This proves the required transport of pointed
functions and compatible heads, with arbitrary integral frozen shear
and arbitrary unimodular frozen block.

At a seed \(s\), an element is \emph{copointed} at \(h\in\Z^m\) if its coefficient at
\(X^h\) is one and its support is contained in \(h-B_s\NN^n\).
Being pointed at \(g\) and copointed at \(g+B_sd\) is called bipointed
with support dimension \(d\in\NN^n\).

\begin{theorem}[Positive DT criterion]\label{thm:criterion}
Let \(A\) lie in a full-rank injective-reachable upper cluster algebra, with
all frozen variables inverted. Suppose a \(\C\)-basis \(\B\) satisfies:
\begin{enumerate}
\item its multiplication constants are in \(\NN\), and frozen Laurent
monomials permute it;
\item it is a complete pointed basis and is adapted at one seed \(t_0\);
\item a DT-type twist \(\eta\) permutes the basis;
\item along one finite mutation path from \(t_0\) to \(t_0[1]\), each newly
created variable belongs to \(\B\).
\end{enumerate}
Then every seed is adapted and \(\B\) is compatibly pointed in every seed.
\end{theorem}
\begin{proof}
First apply Lemma~\ref{lem:CMpositive} along the given path. Every seed on
it becomes adapted. Formula (2.3) and twist/frozen stability put the
injective variables at each such seed in \(\B\). Proposition~\ref{prop:adjacent}
then proves compatibility along the path, in particular at \(t_0,t_0[1]\).

Transport this pair by the twist. A monomial variation maps pointed
polynomials to pointed polynomials by an integral invertible linear
transformation of exponents, and its mutation square commutes tropically.
Since \(\eta\B=\B\), this transports compatibility to every consecutive
pair \(t_0[r],t_0[r+1]\), \(r\in\Z\); use \(\eta^{-1}\) for negative
shifts. It also transports adaptedness. 

Now assume these properties hold for a seed \(s\) and all its shifts.
Fix a mutable \(k\) and write
\(s'[r]=\mu_{\sigma^r k}s[r]\).
At \(s[r]\), the new variable has the form
\[
 x'=X^g(1+Y_{\sigma^r k}).
                                                        \tag{2.4}
\]
Choose the unique \(b_g\in\B\) with this old head. Compatibility at
\(s[r],s[r-1]\), together with the degree/codegree comparison
\cite[Proposition 3.4.5]{Qin23}, makes \(b_g\) bipointed with the same
support dimension as \(x'\), namely \(e_{\sigma^r k}\).
Full rank identifies its possible \(Y\)-exponents with the integral box
\([0,e_{\sigma^r k}]\). This box has only two points. Both endpoint
coefficients are \(1\), so \(b_g=x'\).

Cluster monomials are already known to be compatibly pointed in every
seed; see the discussion
after Qin Proposition 3.4.5 and the sign-coherence results of
\cite[Theorem 5.11]{GHKK18}. Thus (2.4) supplies this support dimension.

Lemma~\ref{lem:CMpositive} makes each \(s'[r]\) adapted; (2.3) puts its
injective variables in the basis. Proposition~\ref{prop:adjacent}
gives compatibility across each edge \(s[r]\to s'[r]\).
The rectangle consisting of two such edges and one shift commutes in
the seed groupoid and under tropical mutation. Composing the three
known compatible maps gives compatibility between \(s'[r]\) and
\(s'[r-1]\). Thus the whole shifted chain has been established for
the arbitrary neighbor \(s'\).

Induction on a finite mutation word reaches every seed. If there are
no mutable variables, the initial pointed assertion already says that
the basis is the Laurent monomial basis.
\end{proof}

\section{The MV basis and the unipotent twist}

Let \(I\) index the simple roots of \(G\). Fix a maximal torus \(T\subset G\), opposite maximal unipotent subgroups
\(N\) and \(U^-\), and put \(\mathfrak n=\operatorname{Lie}(N)\). Choose Chevalley generators \(e_i,f_i\) with
\([e_i,f_i]=\alpha_i^\vee\). Write \(P\) and \(Q\) for the weight and
root lattices, \(P_+\) for the dominant weights, and \(W\) for the Weyl
group. Its longest element is \(w_0\); \(\rho^\vee\) is half the sum of
positive coroots. Denote the fundamental weights by \(\varpi_i\),
characterized by \(\langle\alpha_j^\vee,\varpi_i\rangle=\delta_{ij}\).
For \(\lambda\in P_+\), let \(V_\lambda\) be the
irreducible representation with chosen highest vector \(v_\lambda\).
Put \(\lambda^*=-w_0\lambda\), the highest weight of the dual representation.
Normalize the extremal vectors \(v_{w\lambda}\) by the usual divided
powers of the lowering operators along a reduced expression of \(w\).
For an element of the big cell, \([g]_-\), \([g]_0\), and \([g]_+\)
are the factors in \(g=[g]_- [g]_0 [g]_+\in U^-TN\).
For a weight \(\gamma\) and \(h\in T\), \(h^\gamma\) denotes the value
of its character. Pullback means \(\eta^*b=b\circ\eta\), and
\(\Ad_h(u)=huh^{-1}\).

We use the positive pinning and the Tits lifts
\(\bar s_i=\exp(-e_i)\exp(f_i)\exp(-e_i)\). Let \(\bar w\) lift the longest
Weyl element. Transpose is the antiautomorphism fixing \(T\) and satisfying \(e_i^T=f_i\).
Let
\[
 \eta(u)=[\bar w u^T]_+,\qquad
 \Delta_\lambda(u)=(v_\lambda,u v_{w_0\lambda}),\qquad
 \Psi_\lambda(v)(u)=(v_\lambda,uv),
                                                        \tag{3.1}
\]
using the contravariant form normalized by \((v_\lambda,v_\lambda)=1\).
The map \(\Psi_\lambda:V_\lambda\hookrightarrow\C[N]\) identifies
the MV basis of the representation with a subset of \(\MV\)
\cite[Proposition 6.1]{BKK20}. The MV bases arise from fundamental classes
of the top-dimensional components of intersections of semi-infinite
orbits with affine Grassmannian Schubert varieties under geometric Satake.
Their tensor-product version is the convolution MV basis; its invariant
part is the invariant Satake basis used below \cite[\S\S2--3]{BGL24}.
The open set where all \(\Delta_{\varpi_i}\) are nonzero is the
unipotent cell. The map in (3.1) is its unipotent twist.

\subsection{Extraction from invariant Satake vectors}

\begin{lemma}\label{lem:extraction}
For dominant root-lattice weights \(\lambda,\mu,\nu\), let \(t\) be an
invariant Satake basis vector in
\((V_\lambda\otimes V_\mu\otimes V_\nu)^G\).
Let \(\xi_\nu\in V_\nu^*\) take the value one on \(v_\nu\) and vanish
on every other weight space, and let \(\ell_\lambda\in V_\lambda^*\) take
the value one on \(v_{w_0\lambda}\) and vanish on every other weight space. Then
\[
 \pi(t)=(\ell_\lambda\otimes1\otimes\xi_\nu)t
                                                        \tag{3.2}
\]
is a coefficient-one MV vector in \(V_\mu\).
Conversely, each MV vector occurs in this way after allowing sufficiently
large root-lattice highest weights for the other factors.
\end{lemma}
\begin{proof}
BGL's proof of cyclic rotation explicitly identifies the lowest-first
extraction with the MV basis of the appropriate isotypic highest-weight
space \cite[\S6.1, pp.\ 974--975]{BGL24}. An isotypic summand of strictly smaller
highest weight cannot have the larger highest weight in its weight
support. Thus the quotient is the identity on the weight space
being extracted.

The highest-last extraction is exactly the application of BGL
Theorem 5.13 displayed in that proof: a tensor MV vector whose last
crystal factor is highest projects to its first MV vector, with coefficient
one. Highest elements in the tensor convention being used have such a
last highest factor. This proves (3.2).

For the converse, choose a dominant root-lattice \(\nu\) large enough
that the tensor crystal pair consisting of the prescribed vector and
the highest vector of \(V_\nu\) is highest. Its weight
\(\lambda^*=\nu+\wt(v)\) is dominant and in the root lattice.
The isotypic identification above supplies the invariant Satake vector.
Coherence of MV bases \cite[Proposition 6.1]{BKK20} ensures that every
stable MV function occurs in a sufficiently large such representation.
\end{proof}

\subsection{Rotation of invariant tensors}

First work in the adjoint group, so all highest weights are in the root
lattice and \(\bar w^2=1\). The signed cyclic permutation in BGL
Theorem 6.1 has sign
\((-1)^{\langle2\rho^\vee,\lambda\rangle}=1\) for these weights.
Let
\[
 \theta(g)=\bar w(g^T)^{-1}\bar w^{-1},
\]
the positive pinned diagram automorphism.

On the decorated-flag space \(G/U^-\), a vector \(v\in V_\lambda\)
defines the regular function \(\xi_\lambda(g^{-1}v)\). Apply these three
matrix coefficients to \(t\) to obtain the invariant function
\(F_t\) on triples. Normalize a generic triple as
\[
 (\bar wU^-,\,h_1U^-,\,u h_2U^-).
\]
Common left translation by \(u^{-1}\), followed by (3.2), gives
\[
 F_t=h_1^{-\mu}h_2^{-\nu}b(u),\qquad b=\Psi_\mu(\pi(t)).
                                                        \tag{3.3}
\]

Let \(\rho(F_1,F_2,F_3)=(F_2,F_3,F_1)\) denote left rotation of
decorated flags. For the cyclic-coordinate calculation, put \(l=[u\bar w]_-\) and \(h=[u\bar w]_0\);
then \(l=\eta(u)^T\). After left rotation of the triple, left multiply by
\(\bar w h_1^{-1}l^{-1}\). The normalized coordinates become
\[
 \begin{split}
 h'_1&=\theta(h_1)h_2w_0(h),\\
 h'_2&=\theta(h_1),\\
 u'&=\Ad_{\theta(h_1)}\theta(\eta(u)).
 \end{split}                                             \tag{3.4}
\]
Here \(w_0(h)=\bar w h\bar w^{-1}\). This is the cyclic-coordinate
formula of \cite[Lemma 5.4]{IO23}.

The root degree of \(b\) is
\(\beta=\mu+\nu-\lambda^*\). Substitution of (3.4) into (3.3) gives
\[
 \rho^*F_t
 =h_1^{-\lambda}h_2^{-\mu}
    \Delta_{\mu^*}(u)b(\theta(\eta(u))).
                                                        \tag{3.5}
\]
Pullback by left rotation of flags is right rotation of the tensor.
BGL's invariant Satake basis is preserved by either cyclic direction.
The same extraction calculation on that rotated tensor therefore shows
that the last factor in (3.5) is one MV function.
The pinned diagram automorphism preserves MV vectors: it transports
MV cycles, Chevalley divisors, and their intersection pairings, with the
complex orientation. Equivalently these ordered Chevalley-word pairings
separate the coordinate functions. Consequently
\[
 \Delta_\lambda\,\eta^*(b)\in\MV
 \quad\text{if }\lambda\in Q\cap P_+,\quad
 b\in\MV\cap\im\Psi_\lambda .
                                                        \tag{3.6}
\]
All coefficients in this assertion are exactly one.

\subsection{Frozen closure and removal of the root-lattice restriction}

\begin{proposition}\label{prop:MVtwist}
For every dominant weight \(\lambda\) and
\(b\in\MV\cap\im\Psi_\lambda\),
\(\Delta_\lambda\eta^*(b)\) is one MV basis element.
For every dominant \(\delta\), multiplication by \(\Delta_\delta\)
maps \(\MV\) into \(\MV\).
After freezing is localized and duplicate actual functions are identified,
\(\eta^*\) permutes the localized basis.
\end{proposition}
\begin{proof}
The inverse cyclic rotation and the surjectivity in
Lemma~\ref{lem:extraction} show that every \(c\in\MV\) can be written
\[
 c=\Delta_\kappa\eta^*(a),\qquad
 a\in\MV\cap\im\Psi_\kappa,\quad \kappa\in Q\cap P_+ .
                                                        \tag{3.7}
\]
Explicitly, realize \(c\) by an invariant tensor, rotate that tensor
backwards, and apply (3.5) to the resulting tensor. If its middle
highest weight is \(\mu\) and its extracted function is \(b\), set
\(\kappa=\mu^*\) and \(a=b\circ\theta\).
The pinned diagram automorphism carries \(\im\Psi_\mu\) to
\(\im\Psi_{\mu^*}\), with its MV basis, giving exactly (3.7).
We also use the normalized identity
\(\Delta_{\lambda+\delta}=\Delta_\lambda\Delta_\delta\).
It follows from the highest-weight inclusion
\(V_{\lambda+\delta}\hookrightarrow V_\lambda\otimes V_\delta\),
which sends both the highest and the lowest extremal vectors to their
tensor products with coefficient one.
For root-lattice dominant \(\delta\), coherence puts
\(a\) in \(\im\Psi_{\kappa+\delta}\). Applying (3.6) proves
\(\Delta_\delta c\in\MV\).

For arbitrary dominant \(\delta\), choose \(r\ge1\) with \(r\delta\in Q\).
The flag minor \(d=\Delta_\delta\) is an MV element
\cite[Remark 2.10]{BKK20}; \(d^r c\) is a single unit basis element by
the preceding paragraph. If \(dc\) had two coefficient units in its
nonnegative integral MV expansion, multiplication by \(d^{r-1}\) would
keep at least two: the coordinate ring is a domain and every nonzero
product has a nonzero positive integral expansion. This contradicts
the unit expansion of \(d^r c\). Thus \(dc\in\MV\).
The positivity used here is BKK's fusion multiplication
\cite[Theorem 7.11]{BKK20}.

For arbitrary dominant \(\lambda\), a Gauss-decomposition calculation gives
the regular-function identity
\[
  \Delta_\lambda(u)\Psi_\lambda(v)(\eta(u))
     =(v,u v_{w_0\lambda}) .                            \tag{3.8}
\]
If
\(\bar w^2=s_G\) acts on \(V_\lambda\) by \(s_\lambda\), write
\(\bar w u^T=l h\eta(u)\). Then
\(\xi_\lambda\bar w=s_\lambda\ell_\lambda\). Applying
\(\xi_\lambda\) to the decomposition, and using
\(\xi_\lambda l=\xi_\lambda\), gives
\[
 h^\lambda\Psi_\lambda(v)(\eta(u))
 =s_\lambda\ell_\lambda(u^Tv)
 =s_\lambda(v,u v_{w_0\lambda}).
\]
The extremal vector has norm one for the contravariant form.
Taking \(v=v_\lambda\) yields
\(h^\lambda=s_\lambda\Delta_\lambda(u)\). Substitution cancels
\(s_\lambda\) and proves (3.8).

Choose dominant \(\delta\) with \(\lambda+\delta\in Q\).
The function in (3.8), call it \(f\), is regular, while
\(\Delta_\delta f\) is a single MV element by (3.6) and coherence.
The ideal \(\Delta_\delta A_0\) has basis
\(\Delta_\delta\MV\), a subset of \(\MV\) by the frozen result already
proved. Thus basis compatibility of this ideal forces \(f\in\MV\).

The fundamental \(\Delta\)'s are the frozen variables. Their multiplication
is injective on the basis, so the usual direct-limit localization gives a
basis with duplicate actual functions removed. Identity (3.8), with
\(v=v_{w_0\lambda}\), gives \(\eta^*\Delta_\lambda=\Delta_\lambda^{-1}\).
Thus \(\eta^*\) maps every localized basis element to one. Formula (3.7)
shows conversely that every original MV element, and hence every localized
one, is obtained in this way. The classical unipotent twist is birational
\cite[Proposition 2.20]{KO19},
so these maps are bijective. 
\end{proof}

\section{Pointedness in reduced-word seeds}

\subsection{An ordinary KLR polite comparison basis}

For a homogeneous function \(f\in\C[N]\) of torus weight \(\gamma\),
let \(\Pol(f)\) be the convex hull of those \(\delta\in Q\) for which
the \((\delta,\gamma-\delta)\)-component of its coproduct is nonzero.
The coproduct is \(\Delta f(u,v)=f(uv)\); the torus action is
\((h\cdot f)(u)=f(h^{-1}uh)\). In particular, a function pairing with
\(U(\mathfrak n)_\nu\) has weight \(-\nu\).
We use ordinary quiver Hecke algebras for the symmetrizable Cartan datum,
in characteristic zero, and specialize their restricted integral dual
at \(q=1\), paired with the universal enveloping algebra
\(U(\mathfrak n)\). Here \(Q_+=\sum_i\NN\alpha_i\). Write \(R(\nu)\) for the quiver Hecke algebra of degree \(\nu\in Q_+\),
and use finite-dimensional graded modules, identifying grading shifts
after specialization. For an \(R(\nu)\)-module \(L\), write \(\deg L=\nu\) for its root degree. For a word \(\mathbf j=(j_1,\ldots,j_d)\) of weight
\(\nu=\alpha_{j_1}+\cdots+\alpha_{j_d}\),
\(e(\mathbf j)\) is its word idempotent. The product \(L\circ M\)
is induction from \(R(\alpha)\otimes R(\beta)\) to \(R(\alpha+\beta)\),
and \(\Res_{\alpha,\beta}\) is the corresponding idempotent restriction.
The notation \(\hd\) means the maximal semisimple quotient; in the
instances used below this quotient is simple. The symbol \(\boxtimes\)
denotes the external tensor product of modules.
For a graded simple \(L\), let \(\chi_L\) be its
direct character function:
\[
 \langle e_{j_1}\cdots e_{j_d},\chi_L\rangle
       =\dim_{\C} e(j_1,\ldots,j_d)L.                        \tag{4.1}
\]
Induction gives multiplication and restriction gives coproduct in this
coordinate ring. In one simple-root direction the nil-Hecke
simple has character \(r!\,i^r\), so its pairing with \(e_i^{(r)}\) is
one; the function is \(\zeta_i^r\), where \(\zeta_i\) is the weight
\(-\alpha_i\) function satisfying \(\langle e_i,\zeta_i\rangle=1\).
Here \(e_i^{(r)}=e_i^r/r!\).

We describe the filtration and splitting required of a polite basis in
the positive-degree convention. For a homogeneous function of weight
\(-\nu\), call \(\gamma\in Q_+\) a cut if its coproduct component of
weights \((-\gamma,-\nu+\gamma)\) is nonzero. Fix a real linear
functional \(\theta\) on the root lattice. Project a cut to
\((\htop\gamma,\theta(\gamma))\), where height is the sum of its
simple-root coordinates, and order these pairs by increasing second
coordinate, with smaller first coordinate larger when the second
coordinates agree. The filtration piece at \((r,d)\) consists of functions
all of whose projected cuts have \(\theta(\gamma)<d\), or
\(\theta(\gamma)=d\) and \(\htop\gamma\ge r\).
Taking the coproduct components at the largest pair defines a map on the
associated graded space.

This is Baumann's splitting map \(\Delta'\)
\cite[Proposition 2.9]{Baumann24}, after changing from negative weights to
positive degrees and relabeling \(\theta\) by its negative.
Its factors are the subspaces whose nonempty suffix cuts have strictly
positive \(\theta\), and whose prefix cuts have nonpositive \(\theta\),
respectively. The other splitting uses the opposite endpoint and the
opposite strict/non-strict convention. A basis is polite if it is
homogeneous, contains every \(\zeta_i^r\), spans every piece of these
filtrations by its intersection with that piece, and each splitting maps
the induced basis bijectively to the tensor product of the bases in the
two factors. These are the conditions of
\cite[Definition 3.1]{Baumann24}.

A charge is a linear map from the root lattice to \(\C\) taking positive
roots into an open half-plane. It orders root degrees by argument.
For the charge \(-\theta+i\htop\) used below, the slope of a nonzero
\(\nu\in Q_+\) means \(\theta(\nu)/\htop(\nu)\); increasing slope
corresponds to increasing argument in \((0,\pi)\).
A simple module of degree \(\nu\) is semicuspidal for a charge \(c\)
if every nonempty proper prefix of each word in its character, of degree
\(\gamma\), satisfies \(\arg c(\gamma)\le\arg c(\nu)\), with arguments
chosen in the given half-plane \cite[Definition 2.3]{TW15}.
A pair \((A,B)\) is
\emph{unmixing} if restriction of \(A\circ B\) to their ordered degrees
is exactly \(A\boxtimes B\).

\begin{lemma}\label{lem:KLRpolite}
The ordinary KLR simple-function basis is polite in the sense of
\cite[Definition 3.1]{Baumann24}, in every finite symmetrizable type.
\end{lemma}
\begin{proof}
Homogeneity and the rank-one normalization were just checked.
Restriction has nonnegative simple composition multiplicities, so its
nonzero root-weight cuts are exactly the character-prefix cuts. The
coproduct polytope of (4.1) is the negative of the positive character
polytope.

We verify the extremal splitting condition, including adaptation to the
whole filtration. Write the projected degree of a positive dimension
vector \(\nu\) as \((\htop\nu,\theta(\nu))\), for an arbitrary linear
functional \(\theta\). The relevant order maximizes the second
coordinate and then minimizes height. This is the strict/non-strict
cut in Baumann's splitting map \(\Delta'\); replacing the sign of
\(\theta\) is just a relabeling of the family of all such cuts.

Apply the semicuspidal factorization of
\cite[Theorem 2.4]{TW15} to the charge
\(-\theta+i\htop\), and group the factors of positive slope into their
simple head \(A\), and those of nonpositive slope into their simple head
\(B\). Every nonempty suffix of a character word of \(A\) has positive
\(\theta\), and every prefix of a word of \(B\) has nonpositive
\(\theta\). These facts hold for semicuspidals by their defining slope
inequality, pass to shuffles, and pass to quotients.
A crossing shuffle at the cut \((\deg A,\deg B)\) would identify
a nonempty suffix degree of \(A\) with a nonempty prefix degree of \(B\).
Their \(\theta\)-values have opposite strict/non-strict signs, which is
impossible. Thus \((A,B)\) is unmixing by
\cite[Lemma 2.8]{TW15}. The induction is generated by its restriction at
this cut; every proper submodule has zero restriction there
\cite[Lemma 2.6]{TW15}. Its unique simple quotient is the original \(L\)
by the semicuspidal factorization theorem. Exact restriction therefore gives
\[
 \Res_{\alpha,\beta}L=A\boxtimes B,\qquad
 \alpha=\deg A,\quad\beta=\deg B,                       \tag{4.2}
\]
with multiplicity one.

Any character prefix of \(L\) is a shuffle prefix and has dimension
\(\gamma\) satisfying
\[
 \gamma-\alpha=-\deg(\text{remaining suffix of }A)
                 +\deg(\text{chosen prefix of }B).
\]
Its \(\theta\)-value is at most \(\theta(\alpha)\). Equality forces the
remaining \(A\)-suffix to be empty; equality also of height forces the
\(B\)-prefix to be empty. Hence the largest projected cut is a unique
\emph{root-lattice} cut, \(\alpha\). 

The leading tensor is therefore \(A\boxtimes B\). Distinct simples cannot
have the same leading tensor, since the unmixing induction has a unique
simple head. Leading terms of any finite linear combination cannot cancel,
which proves adaptation to every filtration piece.
Conversely, every pair satisfying the strict/non-strict suffix/prefix
conditions is unmixing and occurs as the extremal restriction of its
unique simple head. Thus the splitting map takes the induced basis
bijectively to the tensor-product basis, with coefficient one.

For the second endpoint, group the semicuspidal factors of nonnegative
slope before those of strictly negative slope. The same argument uses
nonnegative suffix values in the first group and strictly negative prefix
values in the second. It proves adaptation and bijectivity for the other
splitting, with the same unit coefficient.
\end{proof}

The coordinate convention used by KKOP is reversed relative to
(4.1). KKKO \cite[\S\S1,8.2,10.2]{KKKO18} define
\(\langle\iota(u),x\rangle=(u,\varphi(x))\), with \(\varphi\) an
\emph{anti}automorphism sending \(e_i\) to \(f_i\). Consequently
\[
 \Omega_L=\kappa^*\chi_L,\qquad
 \langle e_{j_1}\cdots e_{j_d},\Omega_L\rangle
       =\dim e(j_d,\ldots,j_1)L .                       \tag{4.3}
\]
Here \(\kappa\) fixes the simple root subgroups and reverses multiplication.
Word reversal permutes gradable simples \cite[\S1.7]{TW15}. Thus the
\(\chi\)-basis and the \(\Omega\)-basis are the same set of actual
functions, with reflected indexing. If \(P_L\) is the positive character
polytope and \(\nu=\deg L\), then
\[
 \Pol(\Omega_L)=P_L-\nu,\qquad
 \Pol^\sharp(\Omega_L):=\wt(\Omega_L)-\Pol(\Omega_L)=-P_L.
                                                        \tag{4.4}
\]
The second transformation is fixed on each weight space and preserves
containment.

\subsection{The chamber/exchange-matrix identity}

Let \(\varpi_a^\vee\) be the fundamental coweight characterized by
\(\langle\alpha_b,\varpi_a^\vee\rangle=\delta_{ab}\). The dominant
chamber in the real coweight space is
\[
 C=\{x\in\operatorname{Hom}_{\Z}(Q,\mathbb{R}):
             \langle\alpha_i,x\rangle>0\text{ for all }i\in I\}.
\]
Let \({\bf i}=(i_1,\ldots,i_\ell)\) be a reduced word for \(w_0\).
Put \(w_k=s_{i_1}\cdots s_{i_k}\),
\(\beta_k=w_{k-1}\alpha_{i_k}\), and let \(p(k),s(k)\) be the previous
and next occurrences of \(i_k\). Put \(p(k)=0\) if no previous occurrence exists and \(s(k)=\infty\)
if no next occurrence exists. The vectors \(e_1,\ldots,e_\ell\) are
the standard basis of the exponent lattice. Mutable indices are those with finite
\(s(k)\); final occurrences are frozen. Denote the set of mutable positions by \(J\), and set \(n=|J|\).
Define
\[
 Ke_j=e_j-e_{p(j)},\qquad (Kc)_k=c_k-c_{s(k)}.            \tag{4.5}
\]
Use \(e_0=0\) and \(c_\infty=0\). Set
\(C_{ab}=\langle\alpha_a^\vee,\alpha_b\rangle\).
Qin's full matrix is
\[
 (B_Q)_{jk}=
 \begin{cases}
  1&j=p(k),\\
 -1&j=s(k),\\
 C_{i_j i_k}&j<k<s(j)<s(k),\\
 -C_{i_j i_k}&k<j<s(k)<s(j),\\
 0&\text{otherwise}.
 \end{cases}                                           \tag{4.6}
\]

For a normalized negative MV polytope with edge data \(c\), put
\[
 \mu_{w_k}=-\sum_{j>k}c_j\beta_j,\qquad
 m_k=\min_{x\in P}\langle x,w_k\varpi_{i_k}^\vee\rangle .
\]
 Here the edge data \(c_j\in\NN\) record the edge increments
\(\mu_{w_j}-\mu_{w_{j-1}}=c_j\beta_j\); the normalization is
\(\mu_{w_0}=0\). The vertices \(\mu_w\) minimize the chamber functionals
\(w\varpi_a^\vee\). In (4.7), \(m_{p(k)}\) means \(m_{0,i_k}\) when \(p(k)=0\).
The initial chamber values are
\(m_{0,a}=-\langle\nu,\varpi_a^\vee\rangle\), where
\(\nu=\sum c_j\beta_j\), and the final chamber values are zero.
If \(q_a(k)\) is the latest occurrence of \(a\) before \(k\), using the
initial chamber value \(m_{0,a}\) when there is none, the
coweight reflection formula gives
\[
 c_k=-m_{p(k)}-m_k-\sum_{a\ne i_k}C_{i_k a}m_{q_a(k)}.
                                                        \tag{4.7}
\]
Indeed the new \(i_k\)-coweight is the negative of the old one minus
\(\sum_{a\ne i_k}C_{i_k a}\) times the other chamber coweights, and
the edge increment pairs with it as \(-c_k\).

\begin{lemma}\label{lem:matrix}
Let \(\mathsf W:\Z^\ell\to Q\) be the degree map
\(\mathsf Wc=\sum_j c_j\beta_j\), and let
\[
 H_{kj}=
 \begin{cases}
 -\langle\beta_j,w_k\varpi_{i_k}^\vee\rangle&j>k,\\
 0&j\le k
 \end{cases}
 \quad (k\text{ mutable}).
 \]
Then
\[
 K\delta c=B_QH\delta c\quad\text{whenever }\mathsf W\delta c=0.
                                                        \tag{4.8}
\]
The matrix \(B_Q\) has full column rank. If same-weight MV polytopes
\(P'\subsetneq P\) have the indicated data, then
\[
 Kc(P')-Kc(P)=B_Q n,\qquad
 n\in\NN^n\setminus\{0\}.                              \tag{4.9}
\]
\end{lemma}
\begin{proof}
Take differences of (4.7). Fixed weight makes all initial boundary
differences zero, and final boundary differences are zero as well.
Subtract the equation at \(s(k)\) from the one at \(k\). For each other
label, all interior occurrences cancel, leaving only the two interval
endpoints. Their coefficients are precisely row \(k\) of (4.6).
For a frozen row use \(s(k)=\infty\) and the zero final boundary.
This proves (4.8) with the full frozen rows retained.

More formally, put arbitrary variables at mutable chambers, zero at all
initial and terminal chambers, and define \(E\) by (4.7). The same
telescoping identity is
\[
 KE=B_Q.                                               \tag{4.10}
\]
It holds for any finite word and any matrix with diagonal \(2\).
Here is a direct reconstruction which also proves the full integral-kernel
assertion needed below. At step \(k\), define \(x_k\) by pairing it with
the basis \(w_k\varpi_a^\vee\): its pairings are the current chamber
values for the labels \(a\). Only the \(i_k\)-value changes. The reflection
formula gives \(x_k-x_{k-1}=(Em)_k\beta_k\).
The zero boundaries give \(x_0=x_\ell=0\); hence \(\mathsf WE=0\) and
\(x_k=-\sum_{j>k}(Em)_j\beta_j\), which proves \(HE=1\).

Conversely, for any integral \(c\) with \(\mathsf Wc=0\), put
\(x_k=\sum_{j\le k}c_j\beta_j=-\sum_{j>k}c_j\beta_j\).
Its mutable chamber values are \(Hc\); all initial and terminal values
are zero. Pairing the edge increments with the chamber coweights and
using (4.7) gives \(c=EHc\). Thus
\[
 \ker_{\Z}\mathsf W=E\Z^n,\qquad HE=1.
\]
 Since \(K\) is triangular with diagonal \(1\),
\(B_Q=KE\) has full column rank and (4.8) holds on the whole kernel.

Containment increases every chamber minimum, so
\(n=m(P')-m(P)\ge0\). Formula (4.8) gives (4.9).
The inequality is strict because reduced-word edge data parametrize
MV polytopes injectively.
\end{proof}

For example, for the type \(A_2\) word \((1,2,1)\), the only mutable
position is \(1\), and
\[
 K=\begin{pmatrix}1&0&-1\\0&1&0\\0&0&1\end{pmatrix},
 \qquad B_Q=\begin{pmatrix}0\\1\\-1\end{pmatrix}.
\]
Writing \(u=\left(\begin{smallmatrix}1&a&b\\0&1&c\\0&0&1\end{smallmatrix}\right)\),
the seed is \((X_1,X_2,X_3)=(a,ac-b,b)\). Mutation replaces \(a\)
by \(c\), and
\[
 c=X_1^{-1}X_3(1+X_2X_3^{-1}).
\]
Thus its head is \((-1,0,1)\), and its second exponent differs by
the column \(B_Q\).

\subsection{Laurent support of KLR simples}

For \(0\le a\le b\le\ell\) and a fundamental weight \(\lambda\),
let \(M(w_b\lambda,w_a\lambda)\) denote the self-dual determinantial
simple module of root degree \(w_a\lambda-w_b\lambda\), supplied by
\cite[Proposition 2.2]{KKOP23}. Its function under (4.3) is
\[
 \Omega_{M(w_b\lambda,w_a\lambda)}(u)
       =(v_{w_a\lambda},u v_{w_b\lambda})
\]
\cite[\S\S8--10]{KKKO18}. In particular, the seed variables are
\[
 X_k=\Omega_{M(w_k\varpi_{i_k},\varpi_{i_k})},
 \qquad X_k(u)=(v_{\varpi_{i_k}},u v_{w_k\varpi_{i_k}}).
                                                        \tag{4.11}
\]
These are Qin's negative-unipotent minors transported by transpose
and BGL's positive-unipotent flag minors.

Let \(a(L)\in\NN^\ell\) be KKOP's cuspidal vector:
\[
 L=\hd(S_\ell^{\circ a_\ell}\circ\cdots\circ S_1^{\circ a_1}),
 \quad S_k=M(w_k\varpi_{i_k},w_{k-1}\varpi_{i_k}).
                                                        \tag{4.12}
\]
The order is reversed. The character-polytope path traverses
\(\beta_\ell,\ldots,\beta_1\) in that order, by the convex-order
semicuspidal and polytope results of \cite[\S\S2.2,3.1]{TW15}.
Every prefix root degree of \(S_k\) belongs to
\(Q_+\cap(-w_kQ_+)\), by the determinantial-module construction
\cite[\S2.3]{KKOP23}. A functional on the wall between
\(w_{k-1}C\) and \(w_kC\) is negative on preceding roots, zero on
\(\beta_k\), and positive on following roots. It gives precisely the
semicuspidal cut for the reversed convex order. The general convex-order theorem applies to this order. Negating and reversing this path in (4.4) yields
\[
 \mu_{w_k}(\Pol^\sharp(\Omega_L))
       =-\sum_{j>k}a_j(L)\beta_j .                     \tag{4.13}
\]

Put \(M_j=M(w_j\varpi_{i_j},\varpi_{i_j})\) and, for
\(a\in\NN^\ell\), write \(M(a)\) for the convolution product
of the \(M_j^{\circ a_j}\). These modules commute up to grading shift,
and \(M(a)\) is simple; shifts disappear at \(q=1\).
Choose \(a\in\NN^\ell\) sufficiently large that every composition
factor of \(L\circ M(a)\) is a determinantial monomial \(M(b)\);
such an \(a\) exists by \cite[Corollary 3.4]{KKOP23}.
If its simple head is \(M(b_0)\), then
\[
 b_0-a=Ka(L)
\]
by \cite[Definition 3.7 and Proposition 4.5]{KKOP23}.
We determine the other exponents from the R-matrix inequalities.

A simple module is real if its convolution square is simple, and
affreal if it is real and admits an affinization in the sense of
\cite[\S2]{KP18}. For a pair with an affreal factor,
\(\Lambda(M,N)\) is the degree of its normalized R-matrix
\(M\circ N\to N\circ M\), with the convention of
\cite[Definition 2.6]{KKOP23}.
The head \(M(b_0)\) has multiplicity one
\cite[Proposition 2.7]{KKOP23}. For each \(j\), enlarge the denominator
to \(M(a+te_j)\), for arbitrary \(t\ge0\).
Tensor the surjection \(L\circ M(a)\twoheadrightarrow M(b_0)\)
by \(M(te_j)\). Its target \(M(b_0+te_j)\) is simple, while
the enlarged source has a unique simple head by KKOP Proposition 2.7(ii).
Thus that target is its head. Exact tensoring likewise keeps
\(M(b+te_j)\) as a constituent.
All these denominators are affreal: commuting convolution affinizations
are supplied by \cite[Lemma 2.16]{KP18}, iterated over the determinantial
family, whose individual affreal modules are supplied by
\cite[Theorem 2.4]{KKOP23}.

For a nonhead constituent, KKOP Proposition 2.7(iii)(a) gives
\[
 \Lambda(M(b+te_j),M(a+te_j))
 <\Lambda(M(b_0+te_j),M(a+te_j)).
\]
Bilinearity on the commuting family in KKOP Lemma~2.11 cancels
the terms common to the two sides, leaving
\[
 0<\Lambda(M(b_0-b),M(a))+t\Lambda(M(b_0-b),M_j)
 \qquad(t\in\NN).
\]
The coefficient of \(t\) is therefore nonnegative. For the head itself
the difference is zero. We obtain
\[
 \Lambda(M(b_0-b),M_j)\ge0\qquad\text{for every }j.
                                                        \tag{4.14}
\]
On a difference of exponent vectors \(\Lambda\) denotes its bilinear
extension on the commuting family; the additivity is
\cite[Lemma 2.11]{KKOP23}. Let \(L_{st}=-\Lambda(M_s,M_t)\)
be the skew matrix displayed for this seed; its equality with the actual
R-matrix degrees is \cite[Proposition 2.17]{KKOP23}.
For \(d=b_0-b\), (4.14)
says \(Ld\ge0\). Equal constituent weights give
\(\mathsf WK^{-1}d=0\). By (4.8),
\[
 d=B_Q z,\qquad z=HK^{-1}d\in\Z^n .                    \tag{4.15}
\]

Qin's displayed \(L\) is the same matrix. Its compatibility identity is
\[
 LB_Q=-2D_J,                                          \tag{4.16}
\]
where \(D_J\) is the \(\ell\times n\) matrix with
\((D_J)_{rk}=d_{i_k}\delta_{rk}\) for \(1\le r\le\ell\), \(k\in J\).
Here the positive Weyl-invariant root form is normalized so that
\(d_i=(\alpha_i,\alpha_i)/2\) are positive integral symmetrizers. Put
\(v_a(k)=\varpi_a-w_k\varpi_a
=\sum_{r\le k,\,i_r=a}\beta_r\). The displayed matrix has
\[
 L_{jk}=(v_{i_j}(j),2\varpi_{i_k}-v_{i_k}(k))\quad(j<k).
\]
Let \(\mathsf Q_{rs}=\operatorname{sgn}(r-s)(\beta_r,\beta_s)\).
Telescoping the repeated-label sums gives \(K^TLK=\mathsf Q\).
Explicitly, induction on \(k\) proves
\[
 \sum_{\substack{r,s\le k\\i_r=a,\,i_s=b}}
 \operatorname{sgn}(r-s)(\beta_r,\beta_s)
 =(v_a(k),2\varpi_b-v_b(k));
\]
for a new letter \(a\ne b\), both increments are
\((\beta_k,v_b(k-1))\), since
\((\beta_k,w_{k-1}\varpi_b)=(\alpha_a,\varpi_b)=0\).
The same-label identity is zero by Weyl invariance. Splitting the sum at
the earlier of two positions proves the asserted matrix identity.
For \(c=Em\) the chamber reconstruction above then yields
\[
 (\mathsf Qc)_r=2(\beta_r,x_{r-1})+c_r(\beta_r,\beta_r)
       =2d_{i_r}(m_{p(r)}-m_r).
\]
Equivalently \(\mathsf QE=-2K^TD_J\). Together with \(KE=B_Q\), this proves
\(LB_Q=-2D_J\), including every frozen row.
Combining (4.14)--(4.16) gives \(z\le0\), hence
\[
 b-b_0=B_Qn,\qquad n\in\NN^n .
                                                        \tag{4.17}
\]
For a nonhead factor \(n\ne0\), by head multiplicity one and independence
of determinantial monomials. This proves that the ordinary
simple function is \(Ka(L)\)-pointed, with the sign in (4.6).

\begin{remark}
The matrix \(B_K\) displayed in \cite[\S2.2, equation (2.2)]{KKOP23} is \(-B_Q\),
while its skew matrix is \(L\). Thus those displayed matrices satisfy
\(LB_K=2D_J\). Equations (4.14)--(4.17) fix the support convention used here.
\end{remark}

\subsection{Transfer to MV and complete localized labels}

\begin{proposition}\label{prop:initial}
Every MV basis element is pointed in the seed (4.11), for every
reduced word and every finite symmetrizable root type. After frozen
localization these elements have distinct complete labels \(\Z^\ell\).
\end{proposition}
\begin{proof}
The ordinary KLR function basis is polite by
Lemma~\ref{lem:KLRpolite}, and the MV basis is polite by
\cite[Theorem 4.8]{Baumann24}. Polite triangularity
\cite[Proposition 3.9]{Baumann24} indexes both bases by their coproduct
polytopes. Write \(v_P\) and \(s_P\) for the MV and ordinary KLR
functions indexed by the same polytope \(P\). Then
\[
 v_P=s_P+\sum_{Q\subsetneq P}c_{PQ}s_Q .                \tag{4.18}
\]
The diagonal coefficient is one. The coefficients \(c_{PQ}\) may have either sign.
On a fixed weight space the reflection in (4.4) preserves containment.
Equations (4.9), (4.13), and (4.17) put the entire support of every
off-diagonal summand in the strict positive \(B_Q\)-cone based at the
head of \(s_P\). It cannot alter its unit leading coefficient.

The labels before localization are \(K\NN^\ell\).
For any \(g\in\Z^\ell\), \(K^{-1}g\) is integral. Adding a sufficiently
large exponent at the last occurrence of each simple label adds the
same positive integer to every corresponding coordinate of \(K^{-1}g\).
It therefore makes all these coordinates nonnegative.
The added variables are exactly frozen, so every \(g\) occurs after
localization. If two localized basis elements have the same head,
multiply by a common frozen denominator. Proposition~\ref{prop:MVtwist}
turns both into original MV basis elements with the same initial head;
injectivity of \(K\) and the polytope parametrization make them equal.
The localized labels are consequently complete and distinct.
\end{proof}

\section{Interval minors on the DT path}

A biperfect basis is a weight basis compatible with the left and right
Chevalley crystal operators, with the normalized leading coefficients
specified in \cite[Definition 2.2]{BKK20}. The MV basis is biperfect
\cite[Theorem 6.2]{BKK20}.

\begin{proposition}\label{prop:minors}
Let \(u,v\in W\) satisfy \(v=uw\) and
\(\ell(v)=\ell(u)+\ell(w)\). For every dominant \(\lambda\), the function
\[
 D_{u\lambda,v\lambda}(n)
       =(v_{u\lambda},n v_{v\lambda})                  \tag{5.1}
\]
belongs to every biperfect basis of \(\C[N]\), with coefficient one.
So does each of its nonnegative integral powers.
\end{proposition}
\begin{proof}
For \(u=1\), this is the flag-minor assertion
\cite[Remark 2.10]{BKK20}. Peel a common left prefix:
\(u=s_i u'\), \(v=s_i v'\), with both length increases.
In this proof write \(\mathsf U^+=U(\mathfrak n)\) for the universal
enveloping algebra, distinct from the unipotent groups used in Section~3.
Write \(b'=D_{u'\lambda,v'\lambda}\) and \(b=D_{u\lambda,v\lambda}\).
The vector \(v_{v'\lambda}\) is \(i\)-highest, so \(b'\) annihilates
\(\mathsf U^+e_i\). The vector \(v_{u\lambda}\) is \(i\)-lowest, so \(b\)
annihilates \(e_i\mathsf U^+\).

Let \(s=\bar s_i\), \(T_i=\Ad(s)\). Positive extremal normalization and
\(s^T=s^{-1}\) give
\[
 s^{-1}v_{u\lambda}=v_{u'\lambda},\qquad
 s^{-1}v_{v\lambda}=v_{v'\lambda}.
 \]
For \(a\in\mathsf U^+\cap T_i^{-1}(\mathsf U^+)\), therefore,
\[
 \langle b,T_i(a)\rangle
 =(v_{u\lambda},s a s^{-1}v_{v\lambda})
 =(v_{u'\lambda},a v_{v'\lambda})
 =\langle b',a\rangle .                               \tag{5.2}
\]
BKK Theorem 3.3 identifies this with the inverse Saito reflection
of \(b'\). Uniqueness is at the function level, since
\[
 \mathsf U^+=(\mathsf U^+\cap T_i(\mathsf U^+))\oplus e_i\mathsf U^+ .
 \]
Both the minor and the inverse-Saito basis function vanish on the
second summand and agree on the first by (5.2).
Prepending the common reduced prefix one reflection at a time proves
(5.1). 

The normalized highest-weight inclusion
\(V(d\lambda)\hookrightarrow V(\lambda)^{\otimes d}\)
sends all extremal vectors to their tensor powers. The restricted
contravariant form has the same normalization. Thus
\[
 D_{u\lambda,v\lambda}^{\,d}
       =D_{u(d\lambda),v(d\lambda)},
 \]
which proves the power assertion; \(d=0\) is the unit.
\end{proof}

Let \(k^{\max}\) be the last occurrence of \(i_k\).
After transport by transpose, Qin's interval minor is
\[
 D[j,k]=D_{w_{j-1}\varpi_{i_j},\,w_k\varpi_{i_j}},
 \qquad 1\le j\le k\le\ell,\quad i_j=i_k.
\]
This is (5.1) with \(u=w_{j-1}\), \(v=w_k\), so the
reduced-prefix condition holds.
The powers of the quantum parameter in Qin's normalization specialize to one.
Qin \cite[Theorem 8.2.2]{Qin23}, using Goodearl--Yakimov's cluster
construction, supplies a finite mutation path \(t_0\to t_0[1]\)
whose new variables are these interval minors. Proposition~\ref{prop:minors}
supplies their MV membership.

\section{Proof of the cluster theorem}

\subsection{Identification of the DT twist}

At the seed (4.11), take \(v=v_{w_k\varpi_{i_k}}\) in (3.8).
For mutable \(k\), the result is
\[
 \eta^*X_k=\Delta_{\varpi_{i_k}}^{-1}
       (v_{w_k\varpi_{i_k}},u v_{w_0\varpi_{i_k}})
     =X_{k^{\max}}^{-1} I_k(t_0).                     \tag{6.1}
\]
Indeed, no occurrence of \(i_k\) lies between \(k\) and its successor,
so \(w_{s(k)-1}\varpi_{i_k}=w_k\varpi_{i_k}\); at the last occurrence,
\(w_{k^{\max}}\varpi_{i_k}=w_0\varpi_{i_k}\).
These are exact normalized-vector identities as well: for \(j\ne i\),
both \(e_j\) and \(f_j\) kill the highest vector of \(V_{\varpi_i}\),
so \(\bar s_jv_{\varpi_i}=v_{\varpi_i}\). Each intervening or terminal
Tits factor therefore fixes that vector with scalar \(+1\).
Qin's \(I_k(t_0)=D[s(k),k^{\max}]\) is exactly this matrix coefficient
\cite[Lemma 9.1.3]{Qin23}. For frozen \(j\),
\(\eta^*X_j=X_j^{-1}\).

Thus the map (3.1) agrees on a seed transcendence basis with
Qin's classical specialization of the DT twist
\cite[Theorems 9.4.3--9.4.5]{Qin23}. The positive/negative unipotent
identification is the same transpose used in (4.11) and (5.1).
The classical negative twist of
\cite[Propositions 2.20 and 2.23]{KO19} is
\(\eta^-(z)=[z^T\bar w]_-\); Gauss decomposition gives
\(\eta^-(u^T)=\eta(u)^T\). 
The variation theorem in \cite[\S5]{Qin23} supplies (2.3) in every seed.

\subsection{The adapted starting seed}

One needs only one adapted starting reduced-word seed.
BGL Proposition 7.2 gives it for a word satisfying condition (A).
Such a longest word exists in every finite root system:
choose generic \(x,y\) in the dominant chamber \(C\), and follow the
segment from \(x\) to \(-y\). Choose it to avoid codimension-two faces
of the Weyl fan. It crosses every positive-root wall once, producing
a reduced word for \(w_0\).
Choose successive points \(x_k\) in its chambers. Then
\(x_k-x_{k+1}\) is a positive multiple of \(x+y\), hence belongs to \(C\).
This is precisely condition (A).
BGL's theorem puts every nonnegative monomial in that seed in \(\MV\).
Proposition~\ref{prop:MVtwist} extends this to frozen Laurent factors.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Write \(\Delta_i=\Delta_{\varpi_i}\). Let \(A=A_0[\Delta_i^{-1}:i\in I]\), and let \(\B\) be the localized
MV basis. Positive integral multiplication follows from BKK fusion.
Proposition~\ref{prop:MVtwist} proves frozen and twist stability.
Proposition~\ref{prop:initial} supplies complete distinct pointed labels
in the adapted reduced-word seed just chosen.
The DT identity is (6.1), and the path variables belong to the
basis by Proposition~\ref{prop:minors}.
The standard unipotent cluster realization, with the coordinate
restricted-dual integral form specialized at \(q=1\), is the one
in \cite[\S\S8--9]{Qin23} and \cite[\S2.2]{KKOP23}.
In particular \(A\) lies in the upper cluster algebra. Its initial
exchange matrix has full column rank by Lemma~\ref{lem:matrix};
mutation preserves that rank.

All hypotheses of Theorem~\ref{thm:criterion} now hold.
It gives all cluster monomials in \(\B\) and compatible pointedness
of every \(\B\)-element at every seed.

It remains to remove frozen localization. For every frozen monomial
\(D\), Proposition~\ref{prop:MVtwist} makes
\(D\MV\) a subset of \(\MV\), and it is a basis of the principal ideal
\(DA_0\). If \(D^{-1}b\in\B\) is regular on \(N\), then \(b\in DA_0\).
Since \(b\) is a single original MV basis element, basis compatibility
of that ideal forces \(b=Db_0\) for a single \(b_0\in\MV\).
Consequently
\[
 \B\cap A_0=\MV .
 \]
Ordinary cluster monomials are regular on \(N\), so their localized
membership descends to \(\MV\). Pointedness of every original MV element
is already included in the localized conclusion. This proves both
assertions.
\end{proof}

\begingroup
\small
\raggedright
\setlength{\parskip}{1pt}

\endgroup
\bigskip
\begingroup\small
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}\par
\endgroup
\end{document}